\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace,booktabs}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\conv}{conv}
\newcommand{\papertitle}{Coupled contact shifts in symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{15 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We study bounded second-order perturbations of symmetric decagons near the
orientation tie of the split-amplitude-one family. An exact normalization
reduces the additional shifts to a horizontal contact displacement and
an independent lift of the extra edge vertex. The second-order linear
Banach--Mazur correction is the maximum of three affine functions of these
shifts. Conditional on the stated predecessor results, the unrestricted
and centered vertex indices switch orientation at distinct thresholds
that move by the same amount. A weighted bound from the metric program
offsets the cubic gain in the construction parameter. The sharp cubic
coefficient in the distance scale is \((36+35\sqrt2)/48\) in this bounded
class. Nonzero coupled shifts can attain it.
\end{abstract}
\PaperAssuranceStatus{The results are provisional. ChatGPT reviewed a proof note and
Claude reviewed the manuscript. Exact arithmetic checks cover the limiting metric
certificate and selected expansions and enclosures. The index conclusions
depend on earlier provisional results. Establishing the claims requires
verification of the continuous arguments and the premises used. Qualified
human mathematical examination and formal proof verification are undocumented.}

\section{Setting and statements}

For an origin-symmetric planar convex body \(K\) with interior let
\(N_K(p)=\inf\{t>0:p\in tK\}\). Its vertex index \(V(K)\) is the infimum of
\(\sum_iN_K(p_i)\) over finite sets with \(K\subset\conv\{p_i\}\)
\cite{bl}. Let \(W(K)\) be the same infimum over parallelograms centered
at the origin. With \(e_1=(1,0)\), \(e_2=(0,1)\), put
\[
 \begin{gathered}
 H=\{(x,y): |x|,|y|,|y-x|\le 1\},\\
 \delta(K)=\inf\{\rho-1:\rho\ge1,\ H\subset LK\subset \rho H,\ L\in GL(2,\R)\}.
 \end{gathered}
\]
The affine-regular hexagon is fixed throughout. This convention uses linear maps.

The orientation-switch family gives the cubic coefficient
\(c_*=(36+35\sqrt2)/48\) after subtracting \(\delta^2/4\) from \(W-V\)
\cite[Theorem~2.1]{tie}. Changing the split amplitude within the
longer-split family, or shifting only the inner contact horizontally,
gives no larger coefficient in the respective families \cite{long,hc}.
We allow the split vertex and the extra edge vertex to move together at
second order.

The normalization first fixes the split vertex by changing the construction
parameter. The remaining displacement changes a metric contact and an
enclosure gauge. Seven contact inequalities give a sharp second-order
distance correction. For the enclosure comparison, the competing
orientation has one common minimum for \(V\) and \(W\), so both switches
can only reduce the gap given by diagonal enclosures. The two metric
inequalities used in the final weighted bound account for the entire
possible cubic gain.

Write
\[
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad s_0=2-r,\quad
 \tau=r-1,\quad B=T/2,\quad \beta_*=r/3.
\]
Use the \(g=1\) construction of \cite[Eq.~(1.1)]{hc}. For \(h>0\) define
\begin{equation}\label{eq:chart}
\begin{gathered}
 \beta=\beta_*-\lambda h,\quad P=1+h,\quad \Gamma=G-ah,\quad
 \sigma=s_0+(b+s_0-\beta\tau)h,\\
 U_y=1+\beta h-\beta h^2/\sigma,\qquad
 d=\frac{\Gamma h U_y}{1+\Gamma\beta h},\qquad
 M=\begin{pmatrix}P&\beta h\\ d&U_y\end{pmatrix},\\
 C_v^\eta=(1-h^2/(1-d)+\eta h^2,P),\qquad v=(A,D)=M^{-1}C_v^\eta,\\
 z=(-s,z_y)=M^{-1}(-\sigma,P-\sigma),\qquad
 z^\zeta=z+(0,\zeta h^2),\qquad w=(-1+h,\Gamma h),\\
 K=\conv\{\pm e_1,\pm v,\pm e_2,\pm z^\zeta,\pm w\}.
\end{gathered}
\end{equation}
The positive half of the cyclic labeling is \(e_1,v,e_2,z^\zeta,w\).
The vertices \(w\) and \(-e_1\) split the same limiting hexagon corner.
The insertion \(z^\zeta\) tends to \((-s_0,\tau)\) on the open edge
from \(-e_1\) to \(e_2\). All estimates use bounded closed parameter
boxes in \(a,b,\lambda,\eta,\zeta\). The controls may vary with \(h\).
Put
\[
 S_*=T(1+G\beta_*),\qquad
 a_\beta=\frac{9+8r}{4}+\frac{\beta G}{2},\qquad
 b_\beta=\frac{33}{4}-5r+\frac{\beta s_0}{2},\qquad
 d_a=a_\beta-a,\quad d_b=b_\beta-b .
\]

The three orientations are named by the limiting radial rays
\(e_2\) (orientation zero), \(e_1\) (the competing orientation),
and \((1,1)\) (the diagonal). The index conclusions use five premises
from the author's provisional, unrefereed preprints.

\begin{description}
\item[H1.] \(V(H)=W(H)=3+2r\), and genuine enclosing pentagons of \(H\)
have cost at least six \cite[Theorem~1.1 and \S5]{hex}. The value of
\(V(H)\) corrects the equality claim for affine-regular hexagons
in \cite[abstract and Remark~2 after Theorem~4.1]{bl}.
\item[H2.] The complete minimizing quadrilateral family for \(H\)
consists of the symmetry images of a closed equality segment,
including its endpoints \cite[Lemma~3.1]{oct}.
\item[H3.] The lower comparison in orientation zero holds for every
nearby actual enclosing quadrilateral. The old-octagon estimate and
gauge transfer are in \cite[proof of Proposition~4.1,
Eqs.~(13), (15), (18)--(20)]{nl}\cite[\S3.2]{tie}\cite[\S3.1]{hc}.
\item[H4.] In the competing orientation, the full-objective transverse
comparison reduces to the two radial slots, and the equal-slot
minimum is attained \cite[Lemma~4.1 and Eqs.~(4.1)--(4.4)]{tie}.
\item[H5.] The diagonal comparison for actual enclosures retains
a positive error term through the radial reset, with the cap repair
and gauge comparison given in
\cite[\S2.1 and \S5]{cc}\cite[Lemma~5.1]{tie}\cite[\S3.2]{split}.
\end{description}
Section~\ref{sec:enclosures} explains how these local comparisons
apply after the insertion moves.

\begin{theorem}\label{thm:main}
The body \eqref{eq:chart} is a genuine decagon for sufficiently small
\(h>0\), and
\begin{equation}\label{eq:metric}
 \delta=h+\nu h^2+O(h^3),\qquad
 \nu=\max\left\{\frac{\zeta}{T},
 \frac{\zeta-s_0\eta}{1+s_0},\ \zeta-s_0S_*\right\}.
\end{equation}
This metric statement is independent of H1--H5.

Assume H1--H5 for the remaining conclusions. The competing orientation has a common minimum
for \(V\) and \(W\). On the path
\begin{equation}\label{eq:path}
 a=a_\beta+\sqrt h,\qquad b=b_\beta+\sqrt h,
\end{equation}
with fixed \(\eta,\zeta\), the two local costs for \(V\) cross at
\(\lambda_V(h,\eta,\zeta)\), and the two for \(W\) at
\(\lambda_W(h,\eta,\zeta)\), given by
\begin{equation}\label{eq:switch}
 \begin{aligned}
 \lambda_i(h,\eta,\zeta)
 &=\lambda_i^0-\eta-\frac{T\zeta}{3}
   +\left(\frac13+\frac{5r}{6}\right)\sqrt h+O(h),
       && i=V,W,\\
 \lambda_V^0&=\frac{982+637r}{432},&
 \lambda_W^0&=\frac{910+709r}{432}.
 \end{aligned}
\end{equation}
Here the roots are asserted locally near the respective leading constants,
on parameter intervals containing those roots.

For all bounded controls, set \(q_*=\max\{0,d_a/T^2,Td_b\}\). Then
\begin{equation}\label{eq:bound}
 W-V\le\frac{\delta^2}{4}+
 \left[c_*+\frac{s_0d_a+Gd_b}{8}-Tq_*
              +\frac{\zeta}{4}-\frac{s_0\eta}{8}-\frac{\nu}{2}\right]\delta^3
 +O(\delta^4).
\end{equation}
Both the deficit contribution and the shift contribution in brackets
are nonpositive. The shift contribution vanishes precisely when
\(\eta=s_0\zeta\) and \(\zeta\le S_*\).
For any fixed such pair, \eqref{eq:path} and a fixed
\(\lambda>\lambda_W^0-\eta-T\zeta/3\) attain \(c_*\) in the limit
\((W-V-\delta^2/4)/\delta^3\). Attainment holds within this class
of bounded controls and in boxes that permit the indicated path.
\end{theorem}

\begin{proposition}\label{prop:normal}
Start with a bounded \(g=1\) family near the tie in \eqref{eq:chart}, with
unperturbed insertion and parameter \(u\). With \(e_1,e_2\) fixed, move
\(w,z\) and optionally \(v\) by arbitrary \(O(u^2)\) displacements, and
move their negatives by symmetry. The resulting body has an exact
representation in \eqref{eq:chart} with bounded controls and
\(h=1+w_x=u+O(u^2)\).
\end{proposition}

\section{Exact normalization}\label{sec:normalize}

Start with parameter \(u\). Write the added displacements of \(w,z,v\)
as \(u^2(\xi,\omega),u^2(p,q),u^2(\alpha,\kappa)\), respectively.
The last two controls \(\alpha,\kappa\) may both vanish. In this section
primes denote the controls in the normalized chart. Set
\[
 h=1+w_x=u+\xi u^2,\qquad
 a'=\frac{Gh-w_y}{h^2}=a+G\xi-\omega+O(u).
\]
These equations fix both coordinates of \(w\) exactly. At fixed \(h,a'\),
the other controls \(b',\lambda',\eta'\) are determined by \(s=-z_x\),
\(D\), and \(A-D\). Expanding the inverse of the matrix in \eqref{eq:chart}
gives
\[
 \begin{pmatrix}
 (s-s_0)/h\\ (D-1+(T+\beta_*)h)/h^2\\ (A-D-rh)/h^2
 \end{pmatrix}
 =
 \begin{pmatrix}
 b'\\ D_0(a')+\lambda'\\ L_0(a')+\eta'
 \end{pmatrix}+O(h),
\]
where
\[
 \begin{split}
 D_0(a')&=G+a'+\beta_*(GT+G+T+\beta_*+1/s_0),\\
 L_0(a')&=-G-a'-\beta_*(T+GT+1/s_0).
 \end{split}
\]
The expansion follows by solving \(Mv=C_v^{\eta'}\) and
\(Mz=(-\sigma,P-\sigma)\), as in \cite[\S5]{cc}. The original denominators
have positive limits, so the scaled map extends analytically to \(h=0\).
Its derivative in the three controls is the identity there.
More explicitly, on an enlarged compact box the error and its parameter
derivative are \(O(h)\). The affine inverse of the desired scaled
target stays in a bounded box. Subtracting the analytic error from that
inverse defines a contraction in a fixed ball about it for all small
\(h\), uniformly for bounded targets. This gives an exact local solution
in bounded controls without requiring those controls to be regular in \(h\).

The remaining vertical discrepancy at \(z\) is \(O(h^2)\), since the
normal lift is \(z_y-1+s=Th+O(h^2)\). This discrepancy divided by
\(h^2\) is the exact new control \(\zeta'\). For the leading transformations,
the unlifted normal coordinate has expansion
\[
 z_y-1+s=Th+(-s_0a+Tb-1-2r/3)h^2+O(h^3)
\]
at the tie. In particular its quadratic coefficient is independent
of \(\lambda,\eta\). Comparing coefficients with the three scaled outputs
gives
\begin{equation}\label{eq:control-transform}
 \begin{aligned}
 b'&=b+O(u),&
 \lambda'&=\lambda+(\beta_*-1)\xi+\omega+\kappa+O(u),\\
 \eta'&=\eta+2\xi-\omega+\alpha-\kappa+O(u),&
 \zeta'&=q-p-s_0(r\xi/2+\omega)+O(u).
 \end{aligned}
\end{equation}
This proves Proposition~\ref{prop:normal}. For example, changing only
the split amplitude by \(g=1+\xi u\) corresponds at second order to
\((\xi,\omega)=(\xi,G\xi)\) in these displacements. With initial
\(\eta=0\), the normalized shifts tend to \((-r\xi,-T\xi)\).
They lie on the line \(\eta'=s_0\zeta'\) in the limit. The loss vanishes
on that line up to \(\zeta'=S_*\), as shown below.

\section{The second-order distance}\label{sec:metric}

\subsection{Finite contacts}

Put \(m_0=G+r/2\). The first four ray determinants in the indicated
half-cycle have limits \(1,1,s_0,\tau\). The fifth, between \(w\)
and \(-e_1\), equals \(\Gamma h\). Turns at \(v,e_2\) tend to
\(1,s_0\). The turns at \(z^\zeta,w,-e_1\), divided by \(h\), tend to
\(s_0(m_0-T),T\tau,1\), respectively, by the unshifted calculation
in \cite[\S2.1]{hc}. A bounded quadratic change leaves all these
coefficients unchanged. The ordered rays and the positive turns give
a strictly convex decagon, using symmetry for the other half.

In the image under \(M\), write \(E=Me_1,\ E_2=Me_2,\ J_z=Mz^\zeta\)
and \(E_w=-Mw\). The three principal outer strips are the \(x\)-strip
at \(E\), the \(y\)-strip at \(C_v^\eta\), and the \(y-x\) strip at \(J_z\).
The first two contacts remain exact. The last value changes from \(1+h\)
by \((U_y-\beta h)\zeta h^2=\zeta h^2+O(h^4)\).

Use each inner side form normalized to equal one on the side. The short
side \([E,E_w]\) has form \((1,-h/d)\) and exact contact at \(e_1\).
The form of \([E,C_v^\eta]\) tends to \((1,0)\).
At \(\eta=0\) the point \((1,1)\) has weight
\((1-d)/(1+h-d)\) on \(C_v^0\). Evaluating the moved side form on that
old interpolation gives slack \(\eta h^2+O(h^3)\).

The side \([E_2,J_z]\) has limiting form \((-1,1)\). Its old contact
at \(e_2\) places weight \(\beta h/(\sigma+\beta h)=O(h)\) on the
insertion. Evaluating the moved form using these old weights gives
slack \((\beta_*\zeta/s_0)h^3+O(h^4)\). In particular the order-two
test at \(e_2\) keeps its former right-hand side.
The side \([E_w,-J_z]\) at \(e_1\) contributes another test. Its form
tends to \((1,-1)\) and
\[
 E_w-e_1=-(1+\Gamma\beta)h^2(1,d/h).
\]
Thus its slack is \(S_*h^2+O(h^3)\).
Changing the far endpoint changes the form by \(O(h^2)\), and its
value is still one at \(E_w\). Its slack at \(e_1\) changes by only
\(O(h^4)\).

The complete limiting side list for the parent chart is in
\cite[table in \S2.1]{hc}. The remaining limiting-tight inner tests
have positive order-\(h\) slack. At \(e_1\) these are the sides
\([E,C_v^\eta]\) and \([-E_2,-J_z]\). At \((1,1)\) it is
\([C_v^\eta,E_2]\). At \(e_2\) they are \([C_v^\eta,E_2]\) and
\([J_z,Mw]\), the latter with a positive leading coefficient from
\((m_0-T)/\tau>0\). The remaining limiting-tight outer strips at
\(E,E_2,C_v^\eta,E_w\) also have positive order-\(h\) slack.
The affected side forms have bounded derivatives because their
endpoints have distinct limits and the limiting support lines avoid
zero. The only shrinking side, \([E,E_w]\), is unchanged.
All other tests have strict limiting slack, up to inversion.

\subsection{Matching linear-program bounds}

For a relative adjustment \(I+h^2X\), write
\(X=\left(\begin{smallmatrix} x&y\\ q&t\end{smallmatrix}\right)\) and
use outer factor \(1+h+ch^2\). The outer tests apply the strip forms
at the moving image vertices. The inner tests evaluate the side
forms at the inverse images of the hexagon vertices.
The principal limiting rows and the extra inner row are
\begin{equation}\label{eq:lp}
 \begin{array}{lll}
 x\le c,&q+t\le c,&s_0(x-q)+\tau(t-y)+\zeta\le c,\\
 q\le Gx,&x+y\ge-\eta,&t-y\ge0,\\
 x-q\ge-S_* .
 \end{array}
\end{equation}
For bounded \(X,c\), the finite rows divided by \(h^2\) differ by
\(O(h)\), uniformly. For example, the third strip evaluates \(X\)
at \((-s_0,\tau)\) with row \((-1,1)\), giving the indicated coefficients.
For the short side, evaluating its form at \(X e_1\) gives
\(x-q/G\) to leading order. For the extra side the corresponding
value is \(x-q\). The inner slack values computed above supply the
right-hand sides of the inner rows.

Put \(j=q-x\). The rows imply
\[
 \frac{\zeta-c}{s_0}\le j\le\min(Tc,c+\eta,S_*).
\]
The lower bound uses \(t-y\ge0\). The first upper bound follows from
\(q\le Gx,\ x\le c\), and the second follows from
\(q+t=j+(x+y)+(t-y)\). Eliminating \(j\) gives \(c\ge\nu\), with
\(\nu\) in \eqref{eq:metric}. Equality is feasible by taking
\[
 c=\nu,\qquad j=(\zeta-c)/s_0,\qquad
 x=j/T,\quad q=x+j,\quad y=t=-x-\eta .
\]
These choices include negative \(c\) and ties between the three
planes. To pass to the finite inequalities, increase \(c\) by
\(\epsilon\) and add
\(\epsilon(1/2,-1/4,1/4,0)\) to \((x,y,q,t)\).
The seven slack increments in the order of \eqref{eq:lp} are
\[
 \epsilon\left(\frac12,\frac34,\frac34,
          \frac G2-\frac14,\frac14,\frac14,\frac14\right).
\]
Every margin improves, including the extra side when its plane is active.
Taking \(\epsilon=L_{\rm met}h\) with a sufficiently large constant \(L_{\rm met}\)
absorbs the \(O(h)\) errors without losing the strict first-order
and zeroth-order margins of the other finite tests.
This gives a feasible sandwich and the upper estimate in \eqref{eq:metric}.

\subsection{The scale of optimizing maps}

Common inner and outer ball bounds give attainment of the distance and
bound the relative maps and their inverses. The limiting relative maps
preserve \(H\). After composing with a limiting symmetry, a subsequence
of optimal relative maps has the form \(I+\Delta\) with \(\Delta\to0\).
Suppose \(\|\Delta\|/h^2\) is unbounded and pass to a subsequence where it
tends to infinity. Subtract the six finite principal contact values
before dividing by \(\|\Delta\|\). The upper sandwich gives
\(\delta-h\le Ch^2\), so the scaled allowance \((\delta-h)/\|\Delta\|\) has limsup at most zero.
The order-two shifts and the quadratic inverse-map errors vanish in
the division.

A unit limit of \(\Delta/\|\Delta\|\) therefore satisfies the six
homogeneous principal rows of \eqref{eq:lp}. The first and fourth
imply \(x-q\ge0\), and the sixth gives \(t-y\ge0\).
The third forces both differences to vanish. Then \(x=q=0\), and
the second and fifth give \(t=y=0\). This contradicts unit norm.
Thus the symmetry-adjusted displacements are \(O(h^2)\), uniformly
by the same sequential argument. The exact outer contact at \(E\)
now bounds \(c=(\delta-h)/h^2\) below. All seven finite rows apply
with \(O(h)\) errors, and the same elimination gives
\(c\ge\nu-O(h)\). Together the bounds prove \eqref{eq:metric}.

\section{Actual enclosure minima}\label{sec:enclosures}

\subsection{Localization and the excluded orientation}

Premises H1 and H2 give localization. Premises H3--H5 give the
local comparisons used below. A centered diagonal trial, described in
Section~\ref{sec:diag}, has limiting cost \(3+2r<6\). Each extreme
vertex of an enclosing polygon has gauge at least one. An enclosing
triangle has cost at least six: if its vertices have origin
barycentric weights \(\alpha_i>0\), then symmetry gives
\(N_K(p_i)\ge 1/\alpha_i-1\), and summation gives the bound
\cite[proof of Lemma~2.2]{nl}. One may therefore minimize over
four and five vertices. The common inner and outer balls give
uniform gauge continuity on bounded sets and bound the enclosing
vertices when their total cost is bounded. Compactness yields attainment
and permits passage to a limiting enclosure of \(H\).
By H1 a genuine limiting pentagon costs at least six. If a limiting
slot is redundant or merges with another, removing it lowers
the limiting cost by at least one, contradicting the hexagon minimum.
Complete H2 then localizes all minimizers to the three closed
quadrilateral equality segments, including their endpoints.

To exclude orientation zero, use the horizontal family at
\(\zeta=0\) with the other controls fixed. The Hausdorff change
is \(O(h^2)\), and both bodies have a common inball, so each lies
in a \(1+O(h^2)\) dilation of the other. This changes the
gauges on bounded slots and the cost of a transferred actual
enclosure by \(O(h^2)\). Dilation preserves its limiting orientation.
The comparison in H3 applies to every
nearby actual enclosing quadrilateral. Its leading gap from the
diagonal trial is \(3B(1-\beta_*)h\) with positive coefficient
\cite[\S3.2]{tie}\cite[\S3.1]{hc}.
That estimate uses the proof of \cite[Proposition~4.1,
particularly Eqs.~(13), (15), (18)--(20)]{nl}, with the one-sided
gauge comparison in the cited decagon arguments. The \(O(h^2)\)
transfer preserves the strict exclusion.

\subsection{Exact centering in the competing orientation}

The full-objective estimate in H4
uses radial slots
\[
 q=(-Q+\vartheta y,y),\quad t=(S-\vartheta Y,-Y),\quad
 \vartheta=1/\Gamma,\quad Z=Q+S.
\]
The supports of \((-e_1,w)\), \((e_1,v)\), and
\((w,z^\zeta)\) give the radial gauge lower bound
\[
 Z+\max(0,-a_hy,b_h(y-QJ))+\max(0,-a_hY,b_h(Y-SJ)),
 \qquad J=\Gamma h,
\]
where \(a_h=\vartheta+(1-A)/D\) and
\(b_h=\vartheta n_{\ell,x}+n_{\ell,y}\) for the normalized
support \(n_\ell\) of \((w,z^\zeta)\). The two anchor rows
at each star have positive weights for the selected gauge,
so the full lower objective adds the two smooth intersection costs.
At \(h=0,Z=T\), the slopes in each transverse coordinate on
its three intervals are \(-1/2,\ 1/G-1/2,\ 1/2\).
They retain their signs uniformly near the entire limiting equality
segment. Indeed the shift preserves the support limits, the
anchor determinants and the limiting star derivatives used in
\cite[proof of Lemma~4.1]{tie}. The lower objective decreases
until the upper breakpoint in each coordinate, giving \(q=Qw\)
and \(t=-Sw\).

In the basis \((-w,e_2)\) let \(u_0=A/(1-h)\),
\(v_0=D+Ju_0\), and \(k=v_0-1=(1-\beta)h+O(h^2)\).
The two star denominators \(Z-u_0+kQ\) and \(Z-u_0+kS\)
are uniformly positive. At fixed \(Z\) their sum is fixed, and
convexity of the reciprocal minimizes the lower cost at \(Q=S=Z/2\)
\cite[Eqs.~(4.1)--(4.4)]{tie}. The selected form from \((v,e_2)\)
and the attaining centered contacts depend on \(v,w\).
The unselected containment, gauge and turn tests retain strict
limiting margins, including at the moved insertion.
This proves an exact common centered and unrestricted minimum \(C\)
in the competing orientation. It is the minimum near \(Z=T\) of
\begin{equation}\label{eq:competing}
 Z+2+
 \frac{2\{1-(X_1-X_2)^2Z^2/4\}}{(X_1+X_2)Z/2-1},
 \quad X_1=(1-h)/A,\quad X_2=J+D X_1.
\end{equation}

\subsection{Diagonal cap repair and gauge selection}\label{sec:diag}

Write \(L=A-D\) and \(z_y^\zeta=z_y+\zeta h^2\).
For the radial corners \(-Qv,Sv\) the selected star and its
opposite use \(p(Q,S)\) and \(-p(S,Q)\), respectively, where
\begin{equation}\label{eq:star}
 p(Q,S)=\frac{(AS(LQ-1),\,DQ(1+LS))}{AQ+DS-1}.
\end{equation}
The smooth selected cost, with \(n_u\) the normalized form
of \((z^\zeta,e_2)\), is
\[
 F_h(Q,S)=Q+S+n_u\bigl(p(Q,S)+p(S,Q)\bigr).
\]
The form \(n_u-n_\ell=k_h(z_y^\zeta,s)\) has
\(k_h/h\to(m_0-T)/\tau>0\). Put
\(\mathcal R(Q,Z)=(z_y^\zeta,s)\cdot p(Q,Z-Q)\).
The two possible added gauge costs are the positive parts
of \(-k_h\mathcal R(Q,Z)\) and \(-k_h\mathcal R(S,Z)\).
On the limiting family,
\(\mathcal R(Q,Z)=(Q-\tau Z)/(Z-1)\) and
\(\partial_Q\mathcal R=1/(Z-1)\). Its root \(Q_g(Z)\) near
\(\tau Z\) is smooth with bounded derivative. After ordering \(Q\le S\),
the opposite gauge correction vanishes because \(S\ge Z/2>\tau Z\).

\paragraph{Crux of the diagonal reduction.}
The comparison in H5 concerns actual enclosures off these rays.
In the anchor coordinates of \cite[\S3.2]{split}, let
\(\mathcal E\) be the sum of the absolute transverse displacements
of the two radial slots and the nonnegative containment residuals
of the two stars at their anchor sides. The radial gauge penalty
bounds the transverse part below by a fixed positive multiple.
The anchor matrices remain invertible with positive dual weights.
The two selected star derivatives in the transverse directions sum
to zero at \(h=0\) for each nearby \(Z\). In a fixed small
neighborhood this leaves a positive error allowance.
The extra gauge costs change by at most \(O(h)\mathcal E\) under
reset, since \(n_u-n_\ell=O(h)\). These facts yield the uniform
comparison
\begin{equation}\label{eq:positive-error}
 \operatorname{cost}_K(\mathcal P)\ge
 F_h(Q,S)+k_h\!\sum_{R\in\{Q,S\}}\max(0,-\mathcal R(R,Z))
 +c_{\rm err}\mathcal E,\qquad c_{\rm err}>0 ,
\end{equation}
for an actual enclosure \(\mathcal P\). Here the sum takes both
slots, including multiplicity when \(Q=S\).
The proof of this estimate and the cap repair are in
\cite[\S2.1]{cc} and \cite[Lemma~5.1]{tie}.
The new insertion preserves their strict supporting tests and
limiting derivatives. Raw \(Q,S\) can be below one by at most
the respective transverse errors.

For either radial slot \(R\), the exact split-side determinant is
\begin{equation}\label{eq:cap-det}
 \frac{AhZ(\Gamma A-D)(C_h-R)}{AR+D(Z-R)-1},
 \qquad C_h=\frac{\Gamma}{\Gamma A-D}.
\end{equation}
The determinant changes by \(O(\mathcal E)\) under reset.
Its prefactor is comparable to \(h\), so the cap can be repaired by
increasing the smaller \(Q\) at fixed \(Z\) by at most
\(O(\mathcal E/h)\). The repair also enforces \(Q\ge1\).
It decreases the first gauge correction, and its smooth cost is
at most \(O(h^2)O(\mathcal E/h)\), since the product derivative
is positive and \(O(h^2)\) near \(Z=T\)
\cite[\S5]{cc}. This cost is absorbed by the error allowance in
\eqref{eq:positive-error}. The other containment and turn tests
have strict limiting margins and the anchor incidences are exact.
The repaired \(Q\) is at most \(Z/2\) after choosing the neighborhood
small, since \(C_h\to r>T/2\). These comparisons hold for all
nearby actual quadrilaterals, including ones with transverse error
larger than \(h\).

While the first gauge correction is active its slope is at most
a negative multiple of \(h\), dominating the order-\(h^2\) smooth
cost slope. After the correction vanishes the smooth cost increases
with \(Q\) up to \(Z/2\). The exact minimizing unrestricted pair at
fixed \(Z\) therefore uses
\begin{equation}\label{eq:clip}
 Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\},\qquad S^\sharp=Z-Q^\sharp .
\end{equation}
The centered comparison uses \(Q=S=Z/2\), with strict limiting
cap and gauge margins. Its trial has limiting cost \(3+2r\)
at \(Z=T\). All estimates use fixed neighborhoods, uniform
denominator bounds and strict limiting signs.

Let \(V_d,W_d\) denote the diagonal minima. The exclusion of
orientation zero and the exact common value \(C\) yield
\begin{equation}\label{eq:min}
 V=\min(V_d,C),\quad W=\min(W_d,C),\qquad
 W-V=\min\{W_d-V_d,(C-V_d)_+\}.
\end{equation}
This identity is the reason competing orientations cannot
increase the diagonal gap when the two indices switch at
different parameters.

\section{Switches and the intrinsic cubic coefficient}\label{sec:cubic}

\subsection{Optimized radii and both switches}

At \(h=0\), the two relaxed diagonal branches and the competing
branch have cost \(F_0(Z)=Z+2Z/(Z-1)\), minimized at \(T\) with
curvature \(r\). The first-order functions are unchanged by the
coupled shifts. The two relaxed diagonal branches share stationary
drift \(T^2/4+\beta_*G/2\). The competing branch has drift
\(-(8+5r)/12\) \cite[\S5.2]{tie}.
The stationary radii each equal their drift radius up to
\(O(h^2)\). Bounded positive curvature and separate stationarity
make the corresponding value errors \(O(h^4)\).

At fixed \(Z\), the shift of \(A\) is \(\eta h^2+O(h^3)\) and
the shift of \(D\) is \(O(h^3)\). The selected form \(n_u\) acquires
\(\zeta h^2/s\) in its first coordinate. At \(h=0\) the sum of
the two horizontal star coordinates is \(-Z/(Z-1)\).
Using \eqref{eq:star} for the horizontal perturbation gives the
change of the common second-order diagonal cost function
\begin{equation}\label{eq:diag-change}
 -\frac{\eta Z}{(Z-1)^2}-\frac{\zeta Z}{s_0(Z-1)} .
\end{equation}
The effect on the actual relaxed endpoint stationary radius \(Z_e\)
is \(- (G\eta+T\zeta)h^2/4+O(h^3)\), obtained by differentiating
\eqref{eq:diag-change} at \(T\) and dividing by the limiting curvature
with opposite sign. At fixed \(Z=T\), the cap changes by
\(-2\eta h^2+O(h^3)\) and the gauge residual changes by
\((s_0\eta-\zeta)h^2+O(h^3)\).
Since \(\partial_Z\mathcal R(1,T)\to-\tau/r\), the changes at the
actual optimum are
\begin{align*}
 \Delta\!\left[C_h-(Z_e-1)\right]
 &=\left[\left(\frac G4-2\right)\eta+\frac T4\zeta\right]h^2+O(h^3),\\
 \Delta\mathcal R(1,Z_e)
 &=\left[\left(s_0+\frac14\right)\eta+
           \left(-1+\frac1{4r}\right)\zeta\right]h^2+O(h^3).
\end{align*}
The changes compare with zero shifts at the same remaining controls.
On \eqref{eq:path} the unshifted cap and gauge residual have
positive leading terms \(h^{3/2}/T^2\) and
\((T/r)h^{3/2}\) \cite[\S5.1]{tie}. The bounded quadratic
changes preserve those signs, so \(Q=1\) attains \(V_d\) on this
path, and \(W_d\) uses its separately optimized centered trial.

At \(Z=T\), \eqref{eq:diag-change} is
\(-B\eta-T\zeta/(rs_0)\). From \eqref{eq:competing}, both
\(X_1,X_2\) change by \(-\eta h^2+O(h^3)\), so the competing
branch gains \(T\eta\) at second order and has no \(\zeta\) term.
Subtracting the diagonal cost from the competing one gives the
second-order change \(3B\eta+T\zeta/(rs_0)\).
The baseline unshifted coefficients on \eqref{eq:path}
are \(3B(\lambda-\lambda_i^0)\), and the \(h^{5/2}\)
coefficient is \(-J_5\), where \(J_5=3+7r/4\)
\cite[\S\S5.2--5.3]{tie}. The shift changes the second-order
coefficients and has remainder \(O(h^3)\) here, also in the
\(\lambda\)-derivative. Thus for \(F_i=V_d,W_d\), respectively,
\[
 C-F_i=3B(\lambda-\lambda_i^0+\eta+T\zeta/3)h^2
               -J_5 h^{5/2}+O(h^3).
\]
The scaled difference is analytic in \(\sqrt h,\lambda\) on the
path. Its derivative in \(\lambda\) tends to \(3B>0\), giving
one root near each leading switch. Since \(J_5/(3B)=1/3+5r/6\),
the roots obey \eqref{eq:switch}. The two leading constants differ
by \(1/(12B)>0\). A fixed \(\lambda\) strictly above the shifted
leading centered switch makes both actual minima diagonal for small \(h\).

\subsection{The cubic comparison across both switches}

Put \(m=(z_y^\zeta-1+s)/(sh)\), \(\theta=1-mh\), and \(\Pi=QS\).
The form \(n_u=(-\theta,1)\) gives the rational expression
\cite[\S5]{cc}
\begin{equation}\label{eq:product}
\begin{gathered}
 F_h=Z+\frac{N_0+N_1\Pi}{L_0+L_1\Pi},\qquad
 N_0=Z^2(\theta A^2+D^2)-Z(\theta A+D),\\
 N_1=(A+D)ZL(D-\theta A),\qquad
 L_0=ADZ^2-(A+D)Z+1,\qquad L_1=L^2 .
\end{gathered}
\end{equation}
The derivative in \(\Pi\) is
\((N_1L_0-N_0L_1)/(L_0+L_1\Pi)^2\). The lift changes
\(\theta\) by \(-\zeta h^2/s\). At order \(h^3\),
it contributes \(2 Zr\zeta/s_0\) to \(N_1\) because
\(L=rh+O(h^2)\). Its change in \(N_0L_1\) starts at order four.
Since \(L_0\to(Z-1)^2\), at \(Z=T\) the lift contributes
\(Tr\zeta/s_0\) to the cubic product derivative. Multiplying by
the limiting product width \(T^2/4-(T-1)=\tau^2/4\) gives
\(\zeta/4\). The horizontal contribution is \(-s_0\eta/8\)
by \cite[\S4.2]{hc}. Mixed terms first enter at order four.
The relaxed branches have the same first-order drift, so evaluating
both there incurs \(O(h^4)\) total value error.

For general bounded \(a,b\), the first-order thresholds at \(Z_e\)
have the coefficients of the unshifted problem
\cite[\S6]{tie}. The perturbations change both by \(O(h^2)\),
as they change the smooth residuals and the relaxed optimum at that
order and \(\partial_Q\mathcal R\) is bounded below.
In particular \(Z_e-C_h-1=h d_a/T^2+O(h^2)\) and
\(Q_g(Z_e)-1=hT d_b+O(h^2)\). Therefore
\(Q^\sharp(Z_e)-1=hq_*+O(h^2)\), also at simultaneous
cap and gauge thresholds. The corresponding product increase
is \(\tau q_*h+O(h^2)\). The derivative in \(\Pi\) is then
\(T^2 h^2+O(h^3)\), so the cost increase is
\(Tq_*h^3+O(h^4)\).

For the clipped reoptimization, let \(f(Z)=F_h(1,Z-1)\) and
let \(J(Z)\) be the extra cost from \eqref{eq:clip} at fixed \(Z\).
The root and the cap have bounded Lipschitz constants, and the
product derivative and its first derivatives are \(O(h^2)\) on
the fixed interval. Integrating in the product gives \(J\) a
Lipschitz constant \(O(h^2)\), including when the active branch
changes. For the clipped minimizer \(Z_V\), strong convexity
of \(f\) gives
\[
 \frac{\kappa_0}{2}|Z_V-Z_e|^2
 \le J(Z_e)-J(Z_V)\le C_{\rm Lip}h^2|Z_V-Z_e|,
 \qquad \kappa_0>0 .
\]
Hence the additional radius change is \(O(h^2)\), and using
the computed penalty at \(Z_e\) incurs only \(O(h^4)\) value
error. No differentiability of the clipping maximum is needed.
Combining these changes with the unshifted baseline expansion
\cite[\S6]{tie} gives
\[
 W_d-V_d=\frac{h^2}{4}+
 \left[c_*+\frac{s_0d_a+Gd_b}{8}-Tq_*
             +\frac{\zeta}{4}-\frac{s_0\eta}{8}\right]h^3
 +O(h^4).
\]
Using \eqref{eq:min} bounds the actual gap. By \eqref{eq:metric},
\(h^2/4=\delta^2/4-\nu\delta^3/2+O(\delta^4)\) and
\(h^3=\delta^3+O(\delta^4)\). This proves \eqref{eq:bound}
uniformly for bounded controls.

\paragraph{The weighted metric bound.}
The deficit term in \eqref{eq:bound} is at most \(-3Tq_*/4\)
because \(d_a\le T^2q_*,\,d_b\le q_*/T\) and
\(s_0T^2+G/T=2T\). If \(q_*=0\) both deficits are nonpositive,
and their weighted sum vanishes exactly when both are zero.
For the shift term use the first two metric lower bounds, with
positive weights \(T/4,(1+s_0)/4\) summing to one:
\begin{equation}\label{eq:dual-weight}
 \nu\ge
 \frac{T}{4}\frac{\zeta}{T}
 +\frac{1+s_0}{4}\frac{\zeta-s_0\eta}{1+s_0}
 =\frac{\zeta}{2}-\frac{s_0\eta}{4}.
\end{equation}
This accounts for the entire possible cubic gain from the two
shifts. Equality requires the first two planes to tie, which
is exactly \(\eta=s_0\zeta\). There they equal \(\tau\zeta\),
and the third plane stays at or below this value exactly when
\(\zeta\le S_*\).
Along \eqref{eq:path} the deficit term is \(-\sqrt h/2=o(1)\).
For fixed shifts on the stated part of the equality line and
\(\lambda\) above the shifted centered switch, the true gap
equals the diagonal gap for small \(h\), yielding the prescribed
limit. For example, \((\eta,\zeta)=(s_0,1)\) is a nonzero
attaining pair.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The comparison concerns bounded second-order changes of the specified
first-order profile near the tie. A bound covering other rates of
approach to that profile, the sharp cubic coefficient over arbitrary
decagons, and an effective uniform small-\(h\) cutoff remain open.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version 2.6, editorial edition 2,
and its organization and readability companion \cite{aimr,guide}.
The accompanying Verification and Reproducibility Report maps the
provisional analytic claims to their proof, premises, review and checks.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility for
the work. Codex developed the proof, checks and manuscript. ChatGPT (OpenAI) reviewed the proof note, and Claude (Anthropic)
provided adversarial review of the manuscript.
The extent of the author's technical examination is undocumented.

\paragraph{Tools and supporting material.}
The companion \path{PLANAR_DECAGON_COUPLED_SHIFTS_SUPPORT_V1_20261115.zip}
contains the exact \(\Q(\sqrt2)\) checks, sources and replay instructions.
Its Verification and Reproducibility Report is at
\path{report/PLANAR_DECAGON_COUPLED_SHIFTS_VERIFICATION_REPORT_V1_20261115.pdf}.

\paragraph{Reuse and corrections.}
The intended license for original release material is CC0 1.0.
Third-party material retains its terms. Report corrections with the
edition and affected statement at \url{https://tally.so/r/XxVr7O}.
Released editions will be preserved and substantive corrections linked
to the affected version.

\end{document}